\documentclass[11pt]{article}

\usepackage[a4paper,left=21.5mm,right=21.5mm,top=20mm,bottom=20.5mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools,microtype,booktabs,xcolor}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,calc,positioning}
\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\fi
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\ifdefined\pdfglyphtounicode
\pdfglyphtounicode{parenleftbig}{0028}
\pdfglyphtounicode{parenrightbig}{0029}
\pdfglyphtounicode{parenleftBig}{0028}
\pdfglyphtounicode{parenrightBig}{0029}
\pdfglyphtounicode{parenleftbigg}{0028}
\pdfglyphtounicode{parenrightbigg}{0029}
\pdfglyphtounicode{parenleftBigg}{0028}
\pdfglyphtounicode{parenrightBigg}{0029}
\pdfglyphtounicode{bracketleftbig}{005B}
\pdfglyphtounicode{bracketrightbig}{005D}
\pdfglyphtounicode{bracketleftBig}{005B}
\pdfglyphtounicode{bracketrightBig}{005D}
\pdfglyphtounicode{bracketleftbigg}{005B}
\pdfglyphtounicode{bracketrightbigg}{005D}
\pdfglyphtounicode{bracketleftBigg}{005B}
\pdfglyphtounicode{bracketrightBigg}{005D}
\pdfglyphtounicode{braceleftbig}{007B}
\pdfglyphtounicode{bracerightbig}{007D}
\pdfglyphtounicode{braceleftBig}{007B}
\pdfglyphtounicode{bracerightBig}{007D}
\pdfglyphtounicode{braceleftbigg}{007B}
\pdfglyphtounicode{bracerightbigg}{007D}
\pdfglyphtounicode{braceleftBigg}{007B}
\pdfglyphtounicode{bracerightBigg}{007D}
\pdfglyphtounicode{summationtext}{2211}
\pdfglyphtounicode{summationdisplay}{2211}
\pdfglyphtounicode{producttext}{220F}
\pdfglyphtounicode{productdisplay}{220F}
\pdfglyphtounicode{integraltext}{222B}
\pdfglyphtounicode{integraldisplay}{222B}
\pdfglyphtounicode{parenlefttp}{239B}
\pdfglyphtounicode{parenrighttp}{239E}
\pdfglyphtounicode{parenleftex}{239C}
\pdfglyphtounicode{parenrightex}{239F}
\pdfglyphtounicode{parenleftbt}{239D}
\pdfglyphtounicode{parenrightbt}{23A0}
\fi
\usepackage{hyperref}
\definecolor{ink}{HTML}{152D46}
\definecolor{sea}{HTML}{03695E}
\definecolor{slate}{HTML}{536475}
\hypersetup{linkcolor=sea,citecolor=sea,urlcolor=sea,colorlinks=true,pdfauthor={Nikita Lebedev},pdftitle={Counterexamples to the fractional coloring conjecture for triangle-free degenerate graphs}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\newcommand{\one}{\mathbf 1}

\newcommand{\ud}{\,\mathrm d}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}

\numberwithin{equation}{section}
\title{Counterexamples to the fractional coloring conjecture\\for triangle-free degenerate graphs}
\author{Nikita Lebedev}
\date{January 3, 2027}
\begin{document}
\maketitle

\begin{abstract}
Martinsson and Steiner conjectured that every triangle-free \(d\)-degenerate graph
has fractional chromatic number at most \((1+o(1))d/\log d\).
We disprove this conjecture. For every sufficiently large integer \(d\)
we construct such a graph with fractional chromatic number greater than
\(\tfrac{10}{9}d/\log d\). Allen, Dhawan and Noel proved
the conjectured upper bound when four-cycles are also forbidden.

More generally, for each fixed \(k\ge2\) and all sufficiently large \(d\),
we construct triangle-free \(d\)-degenerate \(k\)-uniform hypergraphs
with fractional chromatic number greater than
\[
           \left(\frac{10}{9}\frac{(k-1)d}{\log d}\right)^{1/(k-1)}.
\]
This gives a negative answer to a question of Basu, Dhawan, Li, Liu,
Luo, Methuku and Vo. The number of vertices is polynomial in \(d\),
with one exponent valid for \(k-1\le c\log d\) for an absolute \(c>0\).
The construction uses the same lists of earlier vertices in several
blocks. An entropy estimate on the reuse of lists gives a probability
measure under which every independent set has small mass. A separate Lean proof verifies
the lower bounds at fixed uniformity without the size estimate.
\end{abstract}

\section{Introduction}

All graphs and hypergraphs are finite. All logarithms are natural.
A graph is \(d\)-degenerate if its vertices can be ordered so that
each vertex has at most \(d\) earlier neighbors. A fractional coloring assigns nonnegative weights to independent sets so that the total weight covering each vertex is at least one. The fractional chromatic number \(\chi_f\) is the minimum total weight. For a nonempty graph, \(1/\chi_f\) is the largest \(p\) for which one can sample an independent set containing each vertex with probability at least \(p\).

Martinsson and Steiner~\cite[Theorem~1.7]{MS} proved that every triangle-free \(d\)-degenerate graph has fractional chromatic number at most \((4+o(1))d/\log d\), establishing the order of magnitude conjectured by Harris~\cite[Conjecture~6.2]{H}. They conjectured that the leading constant can be reduced to one~\cite[Conjecture~5.2(1)]{MS}. Both statements appear in Martinsson's January 2025 preprint~\cite[Theorem~1.2 and Conjecture~1.4(i)]{M}. Allen, Dhawan and Noel~\cite[Theorems~1.3 and~1.4]{ADN} proved the proposed upper bound when there is no four-cycle and constructed matching lower examples of arbitrarily large fixed girth. For triangle-free graphs, Kuang, Lin and Wang~\cite[Theorem~1.7]{KLW}
improved the upper bound to \((2.85+o(1))d/\log d\).

\begin{theorem}\label{thm:graphs}
For every sufficiently large integer \(d\), some triangle-free
\(d\)-degenerate graph \(G\) satisfies
\[
                         \chi_f(G)>\frac{10}{9}\frac d{\log d}.
\]
\end{theorem}

Kuang, Lin and Wang~\cite[Conjecture~7.4]{KLW} also conjectured a leading constant of one.
Theorem~\ref{thm:graphs} refutes the upper bound in
Dhawan, Nguyen and Rathi~\cite[Conjecture~4.1(1)]{DNR}.
Take \(f=d^2+1\). Earlier neighborhoods are independent and \(2d/\log f\sim d/\log d\).

\paragraph{Uniform hypergraphs.}
As in Basu et al.~\cite{BD}, a triangle consists of three edges whose traces on three distinct vertices are the three different pairs. In particular, none of the three vertices belongs to all three edges. A hypergraph is \(d\)-degenerate if some vertex order has at most \(d\) edges ending at each vertex, where an edge ends at its last vertex. Equivalently, every nonempty subhypergraph has a vertex of degree at most \(d\). Use the last vertex for one implication and successively remove a vertex of small degree for the other. An independent set contains no edge, and \(\chi_f\) is defined as for graphs.

Basu et al.~\cite[Question~7.1]{BD} asked whether the leading upper bound
\[
              (1+o(1))\left(\frac{(k-1)d}{\log d}\right)^{1/(k-1)}
\]
holds for triangle-free \(d\)-degenerate \(k\)-uniform hypergraphs.
Dhawan, Li, Methuku, Vo and Yuan~\cite[Theorem~1.5]{DLMV} proved this
bound for hypergraphs of girth at least five and gave matching lower
bounds at large girth. Independently, Yu and Zhang~\cite[Corollary~1.6]{YZ}
proved the upper bound for linear hypergraphs without a Berge four-cycle.
We write \(k=r+1\) throughout.

\begin{theorem}\label{thm:main}
For every fixed integer \(r\ge1\) there is a constant \(C_r\) such that, for all sufficiently large integers \(d\), there is a triangle-free \(d\)-degenerate \((r+1)\)-uniform
hypergraph \(H\) with no repeated edges, on at most \(d^{C_r}\)
vertices, satisfying
\begin{equation}\label{eq:main}
                \chi_f(H)>\left(\frac{10}{9}\frac{rd}{\log d}\right)^{1/r}.
\end{equation}
\end{theorem}

The factor \(10/9\) is inside the \(r\)-th root.
Corollary~\ref{cor:growing} gives an absolute size exponent.
For \(r>1\) our construction can use the same \(r\)-set in many edges.
In a linear hypergraph any two distinct edges meet in at most one
vertex. Dhawan's girth assumption in~\cite[Conjecture~5.3]{D} forces
linearity, so Theorem~\ref{thm:main} does not settle that case for
\(r>1\). For fixed \(k\ge3\), James~\cite{James} reports a Lean proof of
the coefficient-one upper bound for all linear \(d\)-degenerate
\(k\)-uniform hypergraphs. The same bound follows from Tandon's
vertexwise estimate~\cite[Theorem~7.1]{Tandon}.

\subsection{Why reusing a list helps}

In a graph, join a new vertex to a list of earlier vertices.
An independent set \(I\) can contain it only if it misses the list.
Omitting one test vertex costs little, so we build a block of them.
Internal edges limit the density of \(I\) even if every test succeeds.

Allen, Dhawan and Noel~\cite[Sections~3 and~4]{ADN} use ordered random
attachments and exhibit a bipartite example in which many vertices
share an earlier neighborhood. Their example obstructs a particular
sampling algorithm. Here we need a bound that holds for every distribution
on independent sets. A related use of weights on blocks attached
to earlier tuples appears in Brada\v{c} et al.~\cite[Section~4]{BFSSZ}.

Write \(p=\log d/d\). A list \(g\) of about \((\log 2)/p\) uniform
draws from a block where \(I\) has density \(p\) misses \(I\) with
probability close to \(1/2\). Each vertex of a second block tests
many such lists. A random list of a selected vertex must miss \(I\).
If \(I\) again has density \(p\), entropy forces the law of this list
to be nearly uniform on the surviving half.

Two more blocks per list reverse this bias twice. With half the tests
external in each, simultaneous saturation would force their densities, divided
by \(p\), to approach zero and two on a typical surviving list. A new test can use both the original list and draws from the last block, as there are no edges between these two parts. It meets \(I\) faster than fresh uniform draws.
Section~\ref{sec:transfer} quantifies the loss away from saturation. In higher uniformity, a test asks whether all \(r\) members of an earlier set were selected. Using \(r\)-th powers of normalized densities gives the same calculation.

This reuse creates four-cycles in the graph construction.
If a vertex in the first intermediate block tests several vertices
that used the same nonempty list \(g\), all the tested vertices are
common neighbors of that vertex and each member of \(g\). They lie
between the two endpoints in the ordering. Our argument does not
give the extra intersection bound in~\cite[Conjecture~7.6]{KLW}.

Section~\ref{sec:blocks} states the block estimates. A single extension
suffices to disprove the conjecture by~\eqref{eq:one}.
Section~\ref{sec:iterate} derives \(10/9\) by iteration.
Sections~\ref{sec:realize} and~\ref{sec:formal} give the sampled
and formalized constructions.

\section{The block estimates}\label{sec:blocks}

Fix \(r\) and let \(d\) tend to infinity. Set
\[
       L=\frac{\log d}{r},\qquad \rho=\frac Ld,\qquad p=\rho^{1/r}.
\]
A block consists of \(N\) ordered vertices, with a specified set of usable vertices. The fraction declared unusable is \(o(p)\). In evaluating a fixed independent set, remove its unusable vertices everywhere and call the resulting set \(I\). The \emph{score} of a block \(V\) is
\[
            x_V^r,\qquad x_V=\frac{|V\cap I|}{p|V|}.
\]
A \emph{source} is a probability mixture of block scores. Its weights
and all laws used to construct blocks, tails and labels are fixed
before \(I\) is chosen. If the source has value at most \(q+o(1)\) on every \(I\), choose a block with these weights and then a uniform vertex in it. Jensen's inequality shows that the resulting probability measure gives every original independent set mass at most
\begin{equation}\label{eq:dual}
                 p\big((q+o(1))^{1/r}+o(1)\big).
\end{equation}
The last error restores the unusable vertices. Indeed, in any
block their mass is \(o(p)\). If the weights on the blocks are \(w_V\),
then \(\sum_V w_V x_V\le(\sum_V w_V x_V^r)^{1/r}\). Multiplying the fractional covering constraints by this measure and summing gives the reciprocal lower bound on \(\chi_f\).

A \emph{tail} is an \(r\)-set of already present vertices in a single block. A later vertex can form an edge by adjoining itself to a tail. We allow null entries, which give no edge. A tail is active if it is non-null and contained in \(I\). A \emph{label} \(g\) indexes a list of tails. A label survives if no entry is active. Its cost \(s\) means that its length \(m\) satisfies \(m\rho\to s\). We use \(X(g)\) for the survival indicator, \(\nu\) for the label law and \(y=\int X\ud\nu\). All label laws have finite support.

\begin{lemma}[Block construction]\label{lem:blocks}
The following operations can be used in any fixed finite sequence. They give triangle-free \(d\)-degenerate hypergraphs of polynomial order. All estimates hold simultaneously for all independent sets, with errors tending to zero uniformly for fixed parameters.
\begin{enumerate}
\item A source \(A\) has a tail law with probability of activation \(\rho A+o(\rho)\). There is a starting block of score at most \(1+o(1)\).
\item A block using \(\lfloor ad\rfloor\) independent external tails per vertex from a law of activation probability \(\theta\) supplied by the construction, for fixed \(0\le a<1\), can be given score \(c\) satisfying
\begin{equation}\label{eq:external}
                   (1-a)c\le(1-a\theta/\rho)_++o(1).
\end{equation}
Here \(u_+=\max(u,0)\). This applies also to the conditional laws in item~3.
\item Given labels of cost \(s>0\) produced by item 4 subject to the permissibility and per-position bounds in Section~\ref{sec:realize}, one can form a block of score \(B\) using \(\lfloor L/(1+s)\rfloor\) independent label slots per vertex. For each \(I\) there is a function \(b\ge0\) with
\begin{equation}\label{eq:entropy}
 X b=b,\qquad \int b\ud\nu=B,\qquad
             \int b\log b\ud\nu\le sB+o(1).
\end{equation}
The block supplies a tail law for each label \(g\). Writing \(\theta(g)\) for its activation probability, one has
\begin{equation}\label{eq:bridge}
                    \int (b-\theta/\rho)_+\ud\nu=o(1).
\end{equation}
\item Starting labels of cost \(s_0>0\) can be drawn from a source \(A\) with
\begin{equation}\label{eq:origin}
                     y_0=\exp(-s_0 A)+o(1).
\end{equation}
Given a label as in item 3, construct a block \(C_g\) using the conditional law indexed by \(g\), and a block \(D_g\) using the ordinary law from \(C_g\), both by item 2. For each fixed \(t>0\) one can extend the labels to cost \(s+t\) by appending draws from the corresponding \(D_g\). With \(z(g)\) its score, the new survival probability satisfies
\begin{equation}\label{eq:append}
                y'=\int X(g)e^{-tz(g)}\ud\nu(g)+o(1).
\end{equation}
\end{enumerate}
\end{lemma}

Ordinary draws resample the block in a mixture at each draw. The blocks \(C_g\) can be built independently over the same earlier blocks. Similarly the \(D_g\) use only their respective \(C_g\). Their number may depend on \(d\). Section~\ref{sec:realize} proves the lemma. We first give the argument using it.

\section{Passing a label forward}\label{sec:transfer}

Figure~\ref{fig:step} shows the order of the blocks in one extension.
Choose \(u>\ell>0\), set \(\Delta=u-\ell\), and suppose
\[
            a=\frac{\log(u/\ell)}{\Delta}\in(0,1),\qquad
            g_s=\frac{1+\log u-s}{\Delta}>0 .
\]
Use item 3 to form \(B\), and in item 4 use external fractions \(a\) at \(C_g\) and \(1-a\) at \(D_g\). Denote the scores by \(c(g),z(g)\) and their averages over the original label law by \(\bar c,\bar z\). Thus \(B,\bar c,\bar z\) are all sources in the sense of Section~\ref{sec:blocks}.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,>=Stealth,
 block/.style={draw=ink,rounded corners=2pt,fill=white,minimum width=12mm,minimum height=8mm},
 arr/.style={->,line width=0.8pt,draw=ink},
 use/.style={->,line width=0.9pt,draw=sea},
 note/.style={font=\small,text=slate}]
 \node[block] (a) at (0,0) {\(A\)};
 \node[block] (b) at (2.9,0) {\(B\)};
 \node[block] (c) at (6,0) {\(C_g\)};
 \node[block] (d) at (8.8,0) {\(D_g\)};
 \node[block,draw=sea,fill=sea!5] (e) at (12.15,0) {\(B'\)};
 \draw[arr] (a)--node[above,note] {lists \(g\)} (b);
 \draw[arr] (b)--node[above,note] {slot \(g\)} (c);
 \draw[arr] (c)--node[above,note] {tails} (d);
 \draw[use] (d)--node[above,note] {new draws} (e);
 \draw[use] (a.south) .. controls (0,-1.6) and (12.15,-1.6) .. (e.south);
 \node[font=\small,text=sea,fill=white] at (6.08,-1.29) {the original list \(g\)};
\end{tikzpicture}
\caption{The first extension of a label \(g\). An arrow points from a block to a later block using it. The last block draws both parts with the same label. There is no edge between \(A\) and \(D_g\).}
\label{fig:step}
\end{figure}

\begin{lemma}\label{lem:step}
With \(K=1-e^{-t/a}\), one extension gives
\begin{equation}\label{eq:step}
 y'+K\big[(1-a)\bar c+a\bar z+g_s B\big]
       \le (1+K\ell/\Delta)y+K+o(1).
\end{equation}
At any cost \(s\), a last use of item 3 gives \(y\ge e^{-s}B-o(1)\).
\end{lemma}
\begin{proof}
Put \(V=(1-a)c\) and \(U=az\). The first external test gives \(V\le1+o(1)\) uniformly. By~\eqref{eq:external} and~\eqref{eq:bridge},
\[
 \int (V-(1-ab)_+)_+\ud\nu=o(1),\qquad V+U\le1+o(1).
\]
The second estimate is uniform, since \(U\le(1-V)_++o(1)\). For \(w\ge0\) the two tangent lines to \(w\log w\) at \(\ell\) and \(u\) give
\[
        (1-aw)_+\le\frac{u+w(\log w-1-\log u)}{\Delta},
\]
where \(0\log0=0\). Apply this only on \(X=1\). Using~\eqref{eq:entropy} and the support of \(b\) gives
\[
              \int XV\ud\nu\le\frac{u}{\Delta}y-g_s B+o(1).
\]
Since \(XU\ge U+V-(1-X)-XV-o(1)\), it follows that
\[
         \int XU\ud\nu\ge(1-a)\bar c+a\bar z-1-\frac{\ell}{\Delta}y+g_s B-o(1).
\]
On \([0,1]\) the chord gives \(e^{-tU/a}\le1-KU\). The error in extending this estimate to \(U\le1+o(1)\) is \(o(1)\). Multiplying by \(X\) and using~\eqref{eq:append} proves~\eqref{eq:step}. Finally, \(w\log w-sw\ge w-e^s\) on \(w\ge0\). Integrate over \(X=1\) and use~\eqref{eq:entropy} to obtain the last assertion.
\end{proof}

\subsection{A single extension}

A single extension suffices to disprove the conjecture. Let \(\lambda=\log 2\), start with \(A\le1+o(1)\) and take
\[
 s_0=\lambda,\quad \ell=2\lambda,\quad u=4\lambda,\quad t=\log(3/2).
\]
Then \(a=1/2\), \(K=5/9\), and
\(\Gamma=g_{s_0}=(1+\log(2\lambda))/(2\lambda)>0.953\).
By convexity \(y_0\le1-A/2+o(1)\). Write \(B'\) for the last block after the extension. Its score satisfies \(B'/3\le y'+o(1)\). Substitution in~\eqref{eq:step} gives
\begin{equation}\label{eq:one}
         7A+5\Gamma B+\tfrac52(\bar c+\bar z)+3B'\le19+o(1).
\end{equation}
The coefficients sum to \(15+5\Gamma>19\cdot26/25\). Normalizing them gives a source with score strictly below \(25/26\), with fixed slack, for all sufficiently large \(d\). This proves~\eqref{eq:main} with \(26/25\) in place of \(10/9\). The estimate on \(\Gamma\) follows, for example, from \(0.69314<\log2<0.69315\) and \(\log(1.38628)>0.3266\).

\subsection{Iterating the estimate}\label{sec:iterate}

We now improve the constant by a finite sequence of extensions. Call \(q>0\) a bound for a source \(A\) if \(A\le q+o(1)\) for every independent set. Starting at cost \(s_0\), the chord of the exponential gives
\[
        y_0\le1-\sigma_q A+o(1),\qquad
        \sigma_q=(1-e^{-s_0q})/q .
\]
At each subsequent step we have an upper bound on survival equal to a constant \(C\) minus a positive combination of sources, up to \(o(1)\). Write \(P\sigma_q\) for the coefficient of the original \(A\), and \(Q\) for the sum of the other coefficients. Initially \((C,P,Q)=(1,1,0)\). At cost \(s\), Lemma~\ref{lem:step} gives the update
\begin{equation}\label{eq:rec}
 \begin{split}
 D&=1+K\ell/\Delta,\\
 (C,P,Q)&\longleftarrow (DC+K,\ DP,\ DQ+K(1+g_s)).
 \end{split}
\end{equation}
Indeed all existing coefficients are multiplied by \(D\) and the new coefficients are \(K(1-a)\), \(Ka\), \(Kg_s\). At the final cost \(s_*\) add \(e^{-s_*}\) to \(Q\) by using the last block in Lemma~\ref{lem:step}. The normalized combination is a new source with bound
\begin{equation}\label{eq:new}
                        \frac C{P\sigma_q+Q}.
\end{equation}
Its mixture weights are independent of the choice of \(I\).

Here is one choice of parameters. Start at \(s_0=5/8\) and use 160 steps of length \(t=1/128\). At step \(i\), for \(0\le i<160\), use
\[
 x=i/160,\qquad s=5/8+i/128,\qquad \ell=1+\tfrac52x^2,\qquad u=4+3x .
\]
In particular \(1\le\ell<u\), so \(a<1\), and \(s\le15/8<1+\log 4\). With the final addition at \(s_*=15/8\), the bounds are
\begin{equation}\label{eq:numbers}
               C<27.129,\qquad P>8.971,\qquad Q>25.872.
\end{equation}
Substituting them in~\eqref{eq:new} gives a bound below \(0.904\) starting at \(q=1\), and below \(0.8997\) starting at \(q=0.904\). Apply the construction twice. Since \(0.8997<9/10\),~\eqref{eq:dual} gives Theorem~\ref{thm:main}, subject to Lemma~\ref{lem:blocks}.

\paragraph{Checking the constants.}
We give details so that~\eqref{eq:numbers} can be checked with rational arithmetic. For \(1\le v\le7\), put \(z=(v-1)/(v+1)\). Bound \(\log v\) below by \(2\sum_{j=0}^{95}z^{2j+1}/(2j+1)\) and add \(2z^{193}/(193(1-z^2))\) for the upper bound. For \(0\le w\le2\), use the Taylor sums of degrees 31 and 30 at zero as lower and upper bounds on \(e^{-w}\). Round these endpoints outwards to multiples of \(10^{-12}\). Enclose \(K=1-\exp(-t\Delta/\log(u/\ell))\) using the upper logarithm bound for the lower endpoint and conversely. Round \(g_s\) and the lower endpoint of \(D\) down, and the upper endpoint of \(D\) up. In~\eqref{eq:rec} round \(C\) up and \(P,Q\) down using the same grid. All factors in the update are nonnegative. The accompanying arithmetic certificate implements the calculation.

\section{Constructing the blocks}\label{sec:realize}

We prove Lemma~\ref{lem:blocks}. The main point is to make the estimates uniform. The set \(I\) can be chosen after the whole construction, including all labels and all test families, is known.

\subsection{A rule for avoiding triangles}\label{sec:shadow}

Maintain a graph, called the shadow, on the vertices constructed so far. There are two allowed operations.
\begin{enumerate}
\item Designate a new tail on \(r\) old vertices in one block that have pairwise shadow distance greater than two. Insert all pairs in that tail into the shadow.
\item Add a vertex with a list of at most \(d\) earlier tails. Apart from nulls, they must be disjoint, with no shadow edge between different tails. Make a hyperedge by adjoining the vertex to each of these tails, and join the vertex to all their members in the shadow.
\end{enumerate}
For \(r=1\), singletons need no preparation. A block is sealed after the export step in Section~\ref{sec:exports}, before it is used in any later block. No more tails are designated on a sealed block.

Every hyperedge induces a clique in the shadow.
Once two vertices are adjacent, any later hyperedge containing
both must use a previously designated tail containing the pair. Consider a shadow triangle at its first appearance. The first operation can create a triangle only within the new tail, by the distance condition. Every hyperedge containing one of the three pairs must then contain the whole tail, since a shadow edge cannot be put into a new tail. A triangle created by the second operation consists of the new vertex and two members of a single chosen tail. Every hyperedge containing the new vertex and either member of the pair must be the edge just made with that tail. Thus in neither case can the three different pair traces occur. The insertion order certifies \(d\)-degeneracy.
Edges with the same last vertex use disjoint tails, so no edge is repeated.

\subsection{Raw choices and failed rows}\label{sec:rows}

Put \(\delta=d^{-7}\). We maintain the following bounds.
\begin{itemize}
 \item The maximum shadow degree within any completed block is at most \(d^{31}\).
 \item Under any available ordinary or conditional tail law, a specified vertex occurs with probability at most \(d^{-60}\). In any fixed position of the random label list this probability is at most \(d^{-50}\).
 \item Each label list is permissible under the second operation.
\end{itemize}
Orient edges between blocks towards the earlier block, and orient the remaining edges arbitrarily. The maximum outdegree is at most \(rd+d^{31}\le2d^{31}\) for large \(d\). For two independent tail draws with the stated atom bounds, the probability of a shared vertex or an edge between them is at most
\(r(1+4d^{31})d^{-50}\). To see this, condition on one tail and test equality or an arrow from one of its members, then reverse the roles for the other direction. Thus the total probability of a clash across independent external draws in a row is \(o(\delta)\). For labelled rows compare only positions in independently drawn
label slots, even if the indices happen to agree.

Let \(P\) bound the number of earlier vertices that can occur in an external draw
plus the number of label indices used in this block (one for an unlabelled block). Take \(N=\lceil(1+P)d^{200}\rceil\) and \(\gamma=d^3/N\). For each of the \(N\) new vertices, called rows, make the stated external choices independently. In the labelled case the law is uniform on its indices, as arranged
below. Every list has the same length \(m\), counting nulls. After \(i\)
extensions at total cost \(s\), the floor choices give
\(0\le s-m\rho<(i+1)\rho\). Each of the \(n=\lfloor L/(1+s)\rfloor\)
label slots uses \(m\) places, so \(nm\le ds/(1+s)<d\).
The fraction \(\beta_d=1-nm/d\) available for internal tests tends to
\(1/(1+s)\). For ordinary rows it is \(1-\lfloor ad\rfloor/d\).
In row \(j\), each of the remaining \(\beta_d d\) slots uses \(r\)
independent draws. A draw chooses row \(j-i\) with probability
\(\gamma(1-\gamma)^{i-1}\) for \(1\le i<j\), and a dummy otherwise.
A slot containing a dummy is null. These raw choices are independent
across rows, with no conditioning on legality.

Process the rows in order. Require all members of the non-null internal slots to be distinct and at mutual distance greater than two in the current shadow. Require that there is no adjacency from them to the external list, and that the latter is permissible. Designate the new tails and add the row as in Section~\ref{sec:shadow}. The fresh tails can be inserted one after another since no member of a later tuple acquires an incident edge from insertion of an earlier one. During this step impose a within-block degree cap \(d^{30}\). Also require that each earlier external vertex is pointed to by at most \(N d^{-40}\) rows of the current block. Check all requirements before making any insertion. On failure add just the new vertex without earlier edges, declare it unusable and keep its raw data.

With probability tending to one there are at most \(\delta N\) unusable rows. Here are the estimates. The external cap is respected with probability tending to one even using all raw rows, since a row hits any prescribed external vertex with probability at most \(d^{-49}\). Apply a binomial tail bound and sum over the possible external vertices. For the other internal tests condition on all preceding rows. A drawn row index has atom at most \(\gamma\). At most \(O_r(Nd^{-29})\) vertices have within-block degree at least \(d^{30}/2\), by counting the \(O_r(Nd)\) internal incidences so far. An insertion can increase the degree at any one old vertex by at most \(r\) once distinctness holds. Thus the probability of hitting an overloaded vertex is
\(O_r(d\gamma Nd^{-29})=o(\delta)\).

Any vertex of this block has at most \(1+d^{30}+d^{60}\) vertices within two steps staying in the block. There are at most \(rd\,N d^{-40}\) more through earlier external vertices by the cap. Testing all pairs of draws costs at most
\[
          O_r\big(d^2\gamma(1+d^{60}+dN d^{-40})\big)=o(\delta).
\]
Testing for adjacency to the external list costs \(O_r(d^2\gamma N d^{-40})=o(\delta)\). These estimates and the bound for clashes between external draws imply the assertion on unusable rows by Markov's inequality.

\subsection{The cost of selecting vertices}\label{sec:cost}

Fix an earlier set and a proposed subset \(S\) of this block before exposing its raw choices. Set
\[
 u_j=\frac{\one_{\{j\in S\}}}{p},\qquad b_0=0,\qquad
 b_j=(1-\gamma)b_{j-1}+\gamma u_j,\qquad
 x=\frac1N\sum_{j=1}^N u_j.
\]
For \(S\) to consist of usable vertices of an independent set extending the earlier set, no internal tuple of a row \(j\in S\) can have all its choices in \(S\). A raw slot does so with probability \((pb_{j-1})^r\). The probability of this necessary internal event is therefore at most
\begin{equation}\label{eq:energy}
  \exp(-NpL\beta_d W),\qquad
     W=\frac1N\sum_{j=1}^N u_j b_{j-1}^r\ \ge\ x^{r+1}-o(1).
\end{equation}
To verify the inequality, Taylor-expand \(b^{r+1}/(r+1)\) between successive \(b_{j-1}\) and \(b_j\). Since \(b_j-b_{j-1}=\gamma(u_j-b_{j-1})\) and \(0\le b_j\le1/p\), summing gives
\[
 W\ge\frac1N\sum_{j=1}^N b_{j-1}^{r+1}
       -\frac r2\gamma p^{-r-1}.
\]
Here the terminal contribution \(b_N^{r+1}/((r+1)\gamma N)\) was nonnegative. The mean of the \(b_{j-1}\) is \(x-b_N/(\gamma N)\), so Jensen's inequality costs at most another \((r+1)p^{-r-1}/(\gamma N)\). Both errors are \(o(1)\), as \(p^{-r-1}\le d^2\) for large \(d\).

For ordinary external slots put \(a_d=\lfloor ad\rfloor/d\). The external avoidance event on \(S\) has probability at most \(\exp(-NpL\,x a_d\theta/\rho)\). For labelled slots put \(n=\lfloor L/(1+s)\rfloor\). If \(S\ne\varnothing\), let \(R\) be the empirical distribution of the \(n|S|\) slots in its rows. For any specified distribution \(R\) the probability of obtaining this distribution is at most
\[
 \exp(-nNp x\,D(R\Vert\nu)),\qquad
 D(R\Vert\nu)=\sum_g R(g)\log\frac{R(g)}{\nu(g)} .
\]
This follows by comparing the probability under \(\nu\) of each sequence of that type with its probability under \(R\). Also, every observed label must survive if the selected rows are usable and extend the earlier set independently. At \(S=\varnothing\) take \(R=\nu\).

Each external event uses raw choices independent of the internal choices. There are at most \(\exp(Np(Lx+1))\) subsets of size \(Npx\), by the binomial bound, \(\log(1/p)\le L\) and \(x\log(e/x)\le1\). The logarithm of the number of sizes, earlier sets and possible empirical distributions combined is \(O((1+P)\log(dN))=o(Np)\). Consequently a union bound gives, simultaneously for all admissible \(S\), the respective estimates
\begin{align}
 \beta_d x^{r+1}+x a_d\theta/\rho&\le x+o(1),\label{eq:ordinary}\\
 \beta_d x^{r+1}+(n/L)xD(R\Vert\nu)&\le x+o(1).\label{eq:slots}
\end{align}
Indeed, before replacing \(W\) by its lower bound in~\eqref{eq:energy},
a violation with slack \(3/L\) has probability at most \(\exp(-Np(Lx+3))\)
for fixed data. Summing gives at most \(\exp(-2Np+o(Np))\).
We never condition on acceptance of the rows.

In particular \(x=O(1)\). For~\eqref{eq:ordinary}, \(\beta_d=1-a_d\). The positive excess of \(\beta_d x^r\) over \((1-a_d\theta/\rho)_+\), multiplied by \(x\), tends to zero. Since the excess is at most \(x^r\), it also tends to zero itself. Rounding the external fraction costs at most \(1/(d\rho)=1/L\). This proves~\eqref{eq:external} and gives the starting block by taking \(a=0\).

In~\eqref{eq:slots}, \(\beta_d,n/L\to1/(1+s)\). Put \(B=x^r\) and \(b(g)=B R(g)/\nu(g)\). Multiplying by \(x^{r-1}\) first shows that \(BD(R\Vert\nu)\) is bounded and then gives
\[
 \int b\log b\ud\nu=B\log B+BD(R\Vert\nu)
       \le B\log B+(1+s)B-B^2+o(1)\le sB+o(1).
\]
This proves~\eqref{eq:entropy}, including \(B=0\) by continuity.

\subsection{Supplying tails, including conditional laws}\label{sec:exports}

After adding the rows of a block and before sealing it, generate \(M=\lceil N d^{18}\rceil\) independent proposals, each consisting of \(r\) independent uniform vertices of that block. In a labelled block give each proposal the label of a uniform slot of its first vertex. In an unlabelled block use a single trivial label. The marks are retained even for failed proposals.

Accept proposals successively as designated tails if their members are distinct, have pairwise shadow distance greater than two and have within-block degrees at most \(d^{31}/2\). Make every rejected proposal null. The final within-block degree is at most \(d^{31}\). The conditional rejection probability at each step is
\[
        O_r\left(d^{18-31}+\frac{1+d^{62}}{N}+d\,d^{-40}\right)=o(\delta).
\]
The degree test uses the bound \(O_r(Nd^{18})\) on the sum of within-block degrees. The distance test is the one from Section~\ref{sec:rows}, now for uniform choices. Thus at most a \(\delta\) fraction of proposals fail with probability tending to one. For \(r=1\), repeated samples of the same singleton are allowed.

Fix a subset \(S\) of the rows and a set \(Q\) of labels. Before rejections, the chance of a proposal lying in \(S\) and having its label in \(Q\) is exactly
\[
                      (px)^r R(Q),
\]
where \(x,R\) are the density and slot distribution of \(S\) from Section~\ref{sec:cost}. Hoeffding's inequality and a union bound give additive error at most \(\delta\) simultaneously for all such frequencies with probability tending to one. Indeed the exponent is \(2M\delta^2\ge2Nd^4\), whereas there are at most \(2^{N+P+1}\) tests.

We may also require relative error \(O(\delta)\) at every index
in the empirical law of the proposal labels. Indeed, each label has probability at least \(1/(1+P)\), so apply Chernoff bounds first to the \(nN\) raw slots of the labelled block, and then to the proposal labels conditional on these slots. We can also require each vertex to occur in at most \(d^{22}\) proposal positions, by a binomial tail bound with mean \(rM/N\).

Fix a realization meeting all requirements. Choose a label with law \(\nu\), then a uniform proposal with that label. Use the latter distribution also for a conditional draw at a specified label. Even conditionally, each vertex occurs with probability at most \(2d^{22}(1+P)/M\le d^{-60}\). Deletions and reweighting cost only \(O(\delta)\) in each of the absolute frequency estimates. For the selected subset of this block we have, for \emph{every} set \(Q\) of labels,
\[
              \int_Q\theta\ud\nu=\rho B R(Q)+O(\delta)
                    =\rho\int_Q b\ud\nu+O(\delta).
\]
Taking \(Q=\{g:\rho b(g)>\theta(g)\}\) proves~\eqref{eq:bridge}, since \(\delta/\rho=o(1)\). The bound is an average over labels. All proposals at a rare label may be null. Taking all labels gives the ordinary tail law for this block. Mixing these ordinary laws gives item 1 for every source.

\subsection{Making the label laws finite}\label{sec:histories}

To start, take \(\lfloor s_0/\rho\rfloor\) independent tail draws from the source law. For an extension take a label \(g\) with its existing law, retain its list and append \(\lfloor t/\rho\rfloor\) independent tail draws from \(D_g\). No member of the retained list belongs to \(D_g\) or is shadow-adjacent to it. Indeed the rows of \(D_g\) point only within that block and to \(C_g\), both new since the old labels were formed. Thus in both experiments only pairs of independent draws in the fresh part need checking for clashes, conditionally on \(g\) in the second experiment. On a clash replace just the fresh part by nulls of the same length. This changes every survival probability by \(o(\delta)\). From the ordinary tail laws and the bounded scores, the resulting survival probabilities satisfy~\eqref{eq:origin} and~\eqref{eq:append} up to \(O(\rho+\delta/\rho)=o(1)\).

Let \(P'\) be the number of vertices so far. Sample \(\lceil(1+P')d^{200}\rceil\) independent lists at the start, or that many independent extensions for \emph{each} old index in an extension step. Use the uniform law on all resulting indices, retaining repetitions. This preserves the uniform parent law exactly. Hoeffding's inequality gives error at most \(d^{-60}\) simultaneously in all survival probabilities and all position-wise vertex inclusion probabilities. There are at most \(2^{P'}\) subsets to test and only polynomially many position-vertex pairs. At every fixed stage a position has inclusion probability \(O(d^{-60})\) for any given vertex, by inheritance or by the new tail law. The required bound \(d^{-50}\) therefore holds for large \(d\).

For an indexed family, first build all \(C_g\) using the same earlier blocks and indices in \(P\), then all \(D_g\). For \(D_g\) include the vertices of \(C_g\) in \(P\). No other member of the family is needed in the raw tests for that block. In particular, there is no recursion of the block size over the label indices. Sibling blocks have no edges to one another, and adding one cannot change the shadow on previous vertices. Given the previous blocks, one can choose a successful realization for each sibling separately. The deterministic error bounds are common to all of them. Each new label space and each union of sibling blocks still has polynomial order. The number of extensions is fixed before \(d\) tends to infinity. This completes the proof of Lemma~\ref{lem:blocks} and hence of Theorems~\ref{thm:main} and~\ref{thm:graphs}.

\subsection{Uniformity up to a multiple of \texorpdfstring{\(\log d\)}{log d}}\label{sec:growing}

The polynomial construction also admits a single size exponent
and a single threshold on \(d\) for a range of uniformities.
The size exponent below is generous. We do not specify numerical values for \(c\) or \(d_0\).

\begin{corollary}\label{cor:growing}
There are absolute constants \(c>0\) and \(d_0\) such that for every
integer \(d\ge d_0\) and every integer \(1\le r\le c\log d\) the
hypergraph in Theorem~\ref{thm:main} can be chosen on at most
\(d^{263000}\) vertices, with the strict bound~\eqref{eq:main}.
\end{corollary}

\begin{proof}
We first economize on the label and block sizes. In an extension
with \(G\) old indices, sample
\(\lceil(1+P')d^{200}/G\rceil\) extensions of each index instead of
\(\lceil(1+P')d^{200}\rceil\). The parent law is still uniform.
The concentration estimates in Section~\ref{sec:histories} concern
averages over the entire new list space. Hoeffding's inequality
applies to the independent, possibly differently distributed samples,
whose total number is at least \((1+P')d^{200}\).

\pagebreak[3]
Let \(T\) count one plus the current numbers of vertices and label
indices. The labelled block \(B\) has \(O(Td^{200})\) rows and
\(O(Td^{218})\) marked proposals. Let \(P_g\) count the vertices in
the support of the conditional tail law at \(g\). Then
\(\sum_g P_g\le rM_B\), where \(M_B\) is the number of proposals,
since each proposal has just one mark. For \(C_g\) it suffices to
take \(P=P_g+1\). The union bound tests an earlier set only through
its restriction to this support. The cap on the number of rows
using any external vertex is automatic outside the support. Distance
and degree checks still use the entire fixed shadow.
At export \(C_g\) has one label, and the atom bound is \(d^{22}/M\le d^{-60}\).
For \(D_g\) take \(P=|C_g|+1\). The two families therefore have total sizes
\(O(rT d^{418})\) and \(O(rT d^{618})\), respectively. With the
balanced sampling just described, an extension increases \(T\)
to at most \(O(rT d^{818})\). There are 320 extensions. The initial
block, two initial label choices and two terminal blocks each
cost \(O(d^{200})\) as a multiplicative factor. The total order is
\(O(r^{320}d^{262760})\), below the stated bound for
\(r\le\log d\) and sufficiently large \(d\).

It suffices to verify the proof along every sequence \(d\to\infty\)
with \(1\le r=o(\log d)\). Otherwise, taking \(c=1/j\) and
\(d_0=j\) would give a contradicting sequence. Along such a sequence
\(L\to\infty\), \(p\ge d^{-1}\) and \(p^{-r-1}\le d^2\).
All costs, slot fractions in the limit and transfer coefficients are
independent of \(r\).

For clarity we track the factors suppressed in the block estimates.
A row uses at most \(rd\) vertex draws. The external collision
bound summed over pairs is \(O(rd^{-17})\).
During row insertion the sum of internal degrees is \(O(r^2Nd)\).
The probabilities of hitting an overloaded vertex, of a distance
failure among internal draws and of an internal--external adjacency
are bounded respectively by
\[
 O(r^3d^{-25}),\qquad
 O(r^2d^5(d^{60}/N+rd^{-39})),\qquad O(r^2d^{-35}).
\]
These follow by the same counts as in Section~\ref{sec:rows}, with
at most \(rd\) older neighbors per row. At export the corresponding
rejection bound is \(O(r^3d^{-13}+r^2d^{62}/N+r^3d^{-39})\),
using total degree \(O(r^2Nd^{18})\). All these bounds are
\(o(\delta)\), with absolute implied constants. The proposal-position
mean is at most \(2rd^{18}\), still well below \(d^{22}\).
The other concentration estimates use the absolute size exponent
above and \(Np\ge N/d\).

The two errors in~\eqref{eq:energy} total
\(O(rd^5/N+(r+1)/d)=o(1)\).
In~\eqref{eq:ordinary} and~\eqref{eq:slots} we have \(x^r=O(1)\)
uniformly, by splitting at \(x=1\) and dividing by \(x\) above that
point. Hence \(x^{r-1}=O(1)\) as well. To remove the multiplier
\(x\) in~\eqref{eq:ordinary}, the excess is at most \(x^r\le x\)
when \(x\le1\). The entropy and transfer estimates therefore retain
their uniform errors. The final score is at most \(0.8997+o(1)\).
Restoring the discarded vertices adds at most \(\delta/p\) to the
normalized mass. Since \(r\delta/p=o(1)\), this is smaller than the
gap between \(0.8999^{1/r}\) and \(0.9^{1/r}\), which is at least
\(10^{-4}/r\) by the mean value theorem.
\end{proof}

The improvement factor \((10/9)^{1/r}\) tends to one as \(r\) grows.
The negative answer to the proposed leading constant uses each fixed \(r\).

\section{A second realization and formal verification}\label{sec:formal}

Representing every possible row of a finite experiment gives a second
proof of the fractional bound. We outline the construction formalized in
Lean~4, including both rounds of~\eqref{eq:rec}.

\begin{theorem}\label{thm:formal}
For every fixed \(k\ge2\) and all sufficiently large integers \(d\) there is a finite triangle-free \(d\)-degenerate \(k\)-uniform hypergraph with
\[
              \chi_f>\left(\frac{10}{9}\frac{(k-1)d}{\log d}\right)^{1/(k-1)} .
\]
\end{theorem}

The repository at
\href{https://github.com/Farland-science/fractional-coloring}{\texttt{github.com/Farland-science/fractional-coloring}}
contains the Lean sources and both rational checks. The formal statements specify the forbidden pair traces, degeneracy,
and the infimum over fractional covers independently of the construction. The polynomial order in Theorem~\ref{thm:main}
and the uniform range in Corollary~\ref{cor:growing} rely on the sampling
argument in Section~\ref{sec:realize} and are outside the formalization.

\pagebreak[3]
\paragraph{Layers.}
Use \(d^4\) successive layers in each block. Each raw choice of lists is represented by many copies, given equal shares of its probability, with invalid choices making no backward edges. The tails of a layer are designated after adding its vertices. They are linear within the layer and have no Berge triangle. Members of a tail have no common older out-neighbor. The tails used by one new vertex must be disjoint with no shadow edge across different tails. To see why this
excludes triangles, consider the newest layer represented among the
three vertices. If only one vertex is there, the other two must lie
in the same chosen tail, which rules out the required pair traces.
Two vertices in the newest layer would have a common older out-neighbor.
Three would give a Berge triangle within the layer.

For a layer with vertex law \(P\), construct a tail law for each
of several first-coordinate laws \(Q\). For every subset \(S\) of
the layer, the tail must lie in \(S\) with probability at least
\(Q(S)P(S)^{r-1}-o(\rho)\). For \(r=1\) use \(Q\) itself. Otherwise
sample the first vertex from \(Q\) and the rest independently from
\(P\), replacing illegal proposals by legal tails. First choose a large
ratio of proposals to copies per row, then a sufficiently large degree
cap in the catalogue of tails, and finally enough copies. The cap
controls saturation and the number of copies controls collisions and
short paths. In testing a pair for common older neighbors, the second
draw has law \(P\). Its probability of pointing to any of the at most
\(rd\) older neighbors of the first vertex is small by the earlier
tail bounds. A finite exponential potential over subsets enforces
the containment estimates simultaneously.

\paragraph{The entropy estimate.}
Write \(x_j\) for the selected mass in layer \(j\) divided by \(p\),
including selected invalid rows. Put \(M_j=j^{-1}\sum_{i\le j}x_i^r\).
The ordinary block score is \(M_{d^4}\). At \(j>1\) each internal draw uses
the uniform mixture of earlier layers in the block. With \(\beta_d d\)
internal slots and external avoidance probability \(\pi\),
\[
 x_j\le p^{-1}\pi\exp\{-\beta_d L M_{j-1}+o(1)\}+o(1).
\]
We make the error in the single-draw bound small enough to sum over \(d\) draws. For \(\pi>0\), once the previous mean is at least \((1+(\log\pi)/L)_+/\beta_d\), the next density is \(o(1)\), since \(p^{-1}e^{-L}=L^{-1/r}\). At \(\pi=0\) the same conclusion holds directly. An overshoot in the sum of powers costs at most \(p^{-r}\), so the analogue of~\eqref{eq:external} follows for long prefixes.

The labelled block has score \(B=\langle x_j^r\rangle\), with weights
proportional to \(1/j\) on \(d^3<j\le d^4\). The identity
\(x_j^r=M_{j-1}+j(M_j-M_{j-1})\) gives
\[
 \langle x_j^r\rangle=\langle M_{j-1}\rangle+o(1),\qquad
 \langle x_j^r M_{j-1}\rangle
       \ge\langle M_{j-1}\rangle^2-o(1).
\]
For the second estimate telescope squares and use
\(\sum_{j>d^3}(M_j-M_{j-1})^2=O(p^{-2r}d^{-3})\).
Let \(z_j\) be the normalized mass of selected valid rows and \(R_j\)
their random-slot law. The invalid mass in each layer is at most
\(\rho/d^4\). Thus \(0\le x_j^r-z_j^r\le r/d^4\), since \(x_j\le1/p\)
and \(p^r=\rho\). By independence of the raw internal tests, the density
of the selected valid label tuple relative to \(\nu^{\otimes n}\) is at most
\(\exp(-\beta_d L M_{j-1}+o(1))/(p z_j)\) when \(z_j>0\). Subadditivity of entropy and convexity of divergence give
\[
 nD(R_j\Vert\nu)\le\log(1/p)-\log z_j-\beta_d L M_{j-1}+o(1).
\]
Set \(b\ud\nu=\langle z_j^r R_j\rangle\) and \(B_0=\int b\ud\nu=B+o(1)\),
omitting zero terms. By convexity of divergence,
\[
 \int b\log b\ud\nu
 \le B_0\log B_0+\langle z_j^r D(R_j\Vert\nu)\rangle
 \le B_0\log B_0+(1+s)B_0-B_0^2+o(1)\le sB_0+o(1).
\]
Indeed \(n/L,\beta_d\to1/(1+s)\), the prefix means here are bounded,
\(\langle z_j^r M_{j-1}\rangle\ge B_0^2-o(1)\), and \(-z^r\log z\) is bounded above.

For a label \(g\), take \(Q\) to be the row law conditional on a
uniform slot having label \(g\). Its density relative to \(P\) is the
number of occurrences of \(g\) divided by \(n\nu(g)\). It gives the
selected valid rows mass \(p z_jR_j(g)/\nu(g)\), interpreted as zero if \(z_j=0\). Multiplying by
\((p z_j)^{r-1}\) and averaging the containment bounds gives~\eqref{eq:bridge}.
In the transfer the lower bound on \(\int b\ud\nu\) suffices because
\(g_s>0\).
At the final step the tangent estimate gives
\(y\ge e^{-s}\int b\ud\nu-o(1)\ge e^{-s}B-o(1)\).

\pagebreak[3]
\paragraph{The numerical schedule.}
The formal proof verifies all 160 steps of~\eqref{eq:rec}
by rational enclosures. It applies the resulting bound twice, with the incoming error at each step chosen small enough for the required outgoing tolerance. The final normalized score is at most \(0.8997\) for every independent set. If a random independent set covered every vertex with probability at least \((9/10)^{1/r}p\), Jensen's inequality would give expected score at least \(0.9\). Attainment of the minimum fractional cover is also formalized,
giving the strict inequality in Theorem~\ref{thm:formal}.

\paragraph{AI assistance.} Generative AI tools assisted with proof exploration, verification code, and editing. The author is responsible for the paper's entire content.

\end{document}